\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,color}
\definecolor{ink}{rgb}{.06,.23,.31}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={The closure of the rational-distance locus of a triangle},pdfauthor={Lukas Koebis}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\B}{B(A)}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The closure of the rational-distance\\[3pt] locus of a triangle\par}
\medskip
{\normalsize Submitted by Lukas Koebis\par}
\smallskip
{\small 17 December 2026}
\end{center}
\begin{abstract}
For a nondegenerate real triangle, consider all points of the plane at rational distance from its three vertices. We show that the closure of this set is finite, a line with finitely many additional points, two intersecting lines, or the whole plane. If one squared side length is irrational, the whole-plane case is excluded. The essential step is to rule out infinitely many solutions on a smooth conic by combining a pencil of ternary quadratic forms with Faltings's theorem. This lowers Bernhard's seven-anchor threshold to three in the irrational squared-distance case and excludes circles as well. With five or more noncollinear anchors and an irrational squared distance, an infinite solution set lies entirely on a line. We also give a sharp elementary bound of four solutions when one squared distance is transcendental.
\end{abstract}

\section{Statements}
For $A\subset\R^2$, write
\[
  \B=\{P\in\R^2: |P-a|\in\Q\text{ for every }a\in A\}.
\]
We call the members of $A$ anchors. We allow zero distances. All closures below are Euclidean. Noncollinear means that the set as a whole lies on no line.

\begin{theorem}\label{thm:triangle}
If $A$ consists of the vertices of a nondegenerate triangle, then $\overline{\B}$ has one of the following forms.
\begin{enumerate}
\item A finite set, possibly empty.
\item A line together with a finite set, possibly empty, off that line.
\item Two distinct lines meeting at a vertex of the triangle.
\item The entire plane.
\end{enumerate}
The last case occurs exactly when all squared side lengths are rational and $\B$ is nonempty. In the second case all the additional points lie on a single line. Examples below realize two lines, a single line, and a line with a nonempty finite set of additional points.
\end{theorem}

Corvaja, Turchet and Zannier \cite[Theorem~1]{ctz} established the criterion for density, extending Berry \cite{berry}. Barbara and Karam \cite[Section~4]{bk} proved containment in two lines for isosceles triangles with a rational side and an irrational squared side length. In their equal-unit-side case the lines pass through the apex. The issue here is to determine the possible closures for arbitrary shapes and scales, including triangles with no rational side.

Bernhard \cite[Theorem~11.10]{ber} proved that for noncollinear anchors with an irrational squared distance, $\B$ lies in a conic, possibly degenerate, or has at most four points. With seven or more such anchors he also proved finiteness outside certain lines and circles. In Section~11 of \cite{ber}, immediately after the discussion of the arithmetic of seven anchors, he asks about reducing seven by analysing the covers of conics. We answer the question for all noncollinear sets with an irrational squared distance.

\newpage\begin{theorem}\label{thm:general}
Let $A$ be noncollinear and contain two points at irrational squared distance.
\begin{enumerate}
\item Every smooth plane conic contains only finitely many members of $\B$. The set $\B$ is contained in the union of at most two lines or is finite.
\item If $\B$ is infinite, each line $L$ containing infinitely many members of $\B$ contains a dense set of solutions. The anchors off $L$ form exactly two classes under reflection in $L$. Each class has size one or two.
\item If $|A|\ge5$ and $\B$ is infinite, then $\B$ lies entirely on one line. The threshold five is sharp.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:finite}
Suppose $A$ is noncollinear and $|\B|\ge5$. Every squared distance in $A$ is algebraic of degree at most three over $\Q$. If $|A|\ge5$, every such degree is at most two. The cubic bound is attained even for a triangle with at least eight distinct solutions. In particular four is an upper bound for $|\B|$ when some squared distance in $A$ is transcendental, and equality occurs even for a triangle.
\end{theorem}

Theorem~\ref{thm:finite} uses elementary algebra. The finiteness assertions in Theorem~\ref{thm:general} use Faltings's theorem and give no uniform bound in the remaining cases. The conclusions concern irrational \emph{squared} distances. They leave open the general problem of four or more anchors whose squared distances are all rational.

\section{Squared-distance coordinates}
Fix three noncollinear anchors $a_1,a_2,a_3$ including an irrational squared pair. Put $q_i(P)=|P-a_i|^2$ and introduce the real affine coordinates
\[
 (u,v)=(q_2-q_1,q_3-q_1).
\]
The linear part is invertible by noncollinearity. Every solution has $(u,v)\in\Q^2$. In these coordinates the three $q_i$ have the same positive definite quadratic part. After homogenization with $Z$ they are positive semidefinite ternary quadratic forms of rank two, each with kernel the projective point of the corresponding anchor. We use a form and its symmetric matrix interchangeably.

If $q_1$ had rational coefficients then so would $q_2,q_3$. Their kernels would give rational coordinates for the three anchors, making all three squared distances rational. Thus $q_1$ has an irrational coefficient. Expand its coefficients in a basis of their $\Q$-span together with $1$, beginning the basis with $1$. This gives
\[
 q_1=Q+\lambda_1 C_1+\cdots+\lambda_s C_s
\]
with rational forms, $s\ge1$, $C_j\ne0$ and $1,\lambda_1,\ldots,\lambda_s$ linearly independent over $\Q$. Since $q_1(P)$ is rational at every solution, each $C_j$ vanishes there. This recovers the conic restriction of \cite{ber}.

If a smooth conic contains at least five solutions, every $C_j$ is a multiple of its equation by B\'ezout's theorem. The same conclusion holds for five solutions with no three collinear, since any conic through them is smooth. We can therefore use a single rational nonsingular form $C$ and write
\begin{equation}\label{eq:pencil}
 q_i=Q_i+\lambda C,\qquad Q_i\in\Q[u,v,Z]_2,\qquad \lambda\in\R\setminus\Q.
\end{equation}
Indeed all nonzero $C_j$ are rational multiples of $C$, and linear independence with $1$ makes the resulting coefficient $\lambda$ irrational. This works for every anchor, since the affine function $q_i-q_1$ is rational at three noncollinear rational coordinate pairs and hence has rational coefficients. Every solution lies on $C=0$.

\section{A pencil of forms and the conic obstruction}
\begin{lemma}\label{lem:quartic}
In \eqref{eq:pencil}, each $Q_i$ cuts out four distinct points on the smooth projective conic $C=0$ over $\overline{\Q}$.
\end{lemma}
\begin{proof}
The conic has a rational point and is isomorphic to $\PP^1$ over $\Q$. Pulling back $Q_i$ gives a rational binary quartic. It is nonzero since $q_i$ has rank two whereas $C$ has rank three. It has no rational zero. Indeed at a rational zero $p$ we would have $p\trans q_i p=0$, hence $q_i p=0$ by positive semidefiniteness. Then
\[
 Q_i p +\lambda C p=0
\]
would imply $Cp=0$ as a vector, impossible.

Consequently a repeated factor would have to be an irreducible quadratic occurring twice. The quartic would be a rational scalar times the square of a rational binary quadratic. Every binary quadratic arises by restricting a linear form to the parametrized conic, since this restriction is injective between three-dimensional rational spaces. It follows that
\[
 q_i=c\,\ell\ell\trans+\mu C
\]
for a rational column $\ell$, $c\in\Q$ and $\mu\in\lambda+\Q$. The determinant is
\[
 \det(C)\,\mu^2(\mu+c\,\ell\trans C^{-1}\ell).
\]
It cannot vanish for irrational $\mu$, contradicting rank two.
\end{proof}

We recall the covering argument used below. For rational functions $f_1,\ldots,f_m$ on $\PP^1_{\Q}$, let $b$ count the geometric points where at least one function has odd order. Suppose the functions are nonzero and independent modulo squares over $\overline{\Q}(t)$. The smooth projective curve obtained by adjoining their square roots is geometrically connected of degree $D=2^m$ over the line. At a geometric point every unit is a square in the completed local ring. Thus inertia has order two at the $b$ points and is trivial elsewhere. Riemann--Hurwitz gives
\begin{equation}\label{eq:rh}
 2g-2=D(-2+b/2).
\end{equation}
If $b>4$, Faltings's theorem \cite{falt} implies that only finitely many rational parameters give simultaneous rational squares. At any parameter away from the finitely many zeros and poles, such squares give a rational point of the smooth cover.

\begin{proof}[Proof of Theorem~\ref{thm:general}(1)]
Suppose a smooth conic contains infinitely many solutions. Apply \eqref{eq:pencil} and Lemma~\ref{lem:quartic}. The three quartics for the initial anchors cannot all have the same zero divisor. Otherwise they would be proportional, although their differences from the first include $uZ$ and $vZ$, linearly independent when restricted to the conic. Choose two with distinct zero divisors. On the parametrized conic the functions $Q_i/Z^2$ for these two have distinct nonempty odd-order supports of size four, hence are independent modulo squares. Their union has size at least five. Equation~\eqref{eq:rh} and Faltings's theorem contradict the assumed infinitude.

The nonzero equation $C_1=0$ from the coefficient expansion contains $\B$. If this set is infinite, the equation is singular and its real affine locus is contained in at most two lines.
\end{proof}

\section{Lines and reflection classes}
On a line $L$ containing three solutions choose a real affine parameter $t$ taking values $0,1$ at two of them. The coordinates $(u,v)$ vary affinely with rational coefficients, and all solutions on $L$ have rational parameter. Write
\begin{equation}\label{eq:line}
 q_i|_L=d(t-b_i)^2+h_i^2,\qquad d>0,
\end{equation}
where $b_i$ is the parameter of the perpendicular projection and $h_i$ a signed height. Interpolation at three rational parameters gives $d,b_i,h_i^2\in\Q$. In particular
\begin{equation}\label{eq:squares}
 |a_i-a_j|^2=d(b_i-b_j)^2+h_i^2+h_j^2-2h_i h_j .
\end{equation}

Suppose now that $L$ contains infinitely many solutions. Two off-line anchors give the same quadratic in \eqref{eq:line} exactly when they coincide or are reflections of each other. Different classes give disjoint pairs of nonreal roots. Three classes would give three independent functions with six branch points, impossible by \eqref{eq:rh} and Faltings's theorem. There must be at least two classes by \eqref{eq:squares}, and their representative heights have irrational product and irrational ratio.

Let $f,g$ be the two quadratics. If some anchor lies on $L$, then $d$ is a rational square by evaluating at a solution different from that anchor. Hence every on-line anchor imposes an automatic condition at rational $t$. The solutions on $L$ are precisely the rational parameters at which $f,g$ are both rational squares. The smooth projective cover
\[
 Y_1^2=f(t),\qquad Y_2^2=g(t)
\]
has genus one by \eqref{eq:rh}. It has a rational point and, taking this as origin, is an elliptic curve with infinitely many rational points. The closure of its rational points contains the identity component of its real points. Indeed the component group is finite, and an infinite subgroup of the circle is dense. The projection of that component to $\PP^1(\R)$ is open by absence of real ramification and closed by compactness. It is therefore surjective. This proves density on $L$, and completes part~(2).

In orthonormal coordinates write the anchors as $(\sqrt d\,b_i,h_i)$ and a candidate solution as $(\sqrt d\,s,y)$. If two anchors lie on $L$, subtracting their squared-distance equations gives $s\in\Q$. Comparison with these equations then gives $yh_i\in\Q$ for every $i$. This forces $y=0$ by the irrational height ratio. If both off-line classes occur as full reflected pairs, subtraction within each pair gives the same conclusion. With at least five anchors one of these alternatives holds. This proves part~(3), apart from sharpness.

\section{Triangles}
If the three squared side lengths are rational, \cite[Theorem~1]{ctz} implies that $\B$ is empty or dense. Otherwise Theorem~\ref{thm:general} proves all of the classification in Theorem~\ref{thm:triangle} except the assertion about the intersection of two lines containing infinitely many solutions. Write these lines as $L,M$.

First suppose $L$ contains an anchor $a_i$. Its coordinates $(u,v)$ are rational by \eqref{eq:line} and the affine parametrization. The nonzero rational form $C_1$ in the coefficient expansion must factor as the product of the two lines up to a scalar, and all the $C_j$ are rational multiples of it. Thus \eqref{eq:pencil} holds for this singular $C=C_1$ as well. Since $q_i$ kills the rational representative of $a_i$, so does $C$. Its kernel consists of the intersection of the two projective lines, proving the assertion.

Otherwise the three anchors must comprise a reflected pair and one other point. In orthonormal coordinates with the midpoint of the pair at the origin, write the anchors as $(0,\pm h)$ and $(D,k)$, with $L$ the horizontal axis. Here $h^2,k^2,D^2$ are rational, $hk$ irrational and $D\ne0$. For a solution $(x,y)$ off $L$, subtraction and addition of the first two squared distances give $hy,x^2+y^2\in\Q$, hence $y^2,x^2\in\Q$. The third equation gives $Dx+ky\in\Q$. Since $ky$ is irrational and $(ky)^2,(Dx)^2$ are rational, this sum must vanish. Thus $M$ is the perpendicular to $(D,k)$ through the origin. The three anchors are all off $M$, with three distinct projections on it. This contradicts the two-class conclusion of Theorem~\ref{thm:general} and finishes the proof of Theorem~\ref{thm:triangle}.

\section{Examples on one or two lines}
The following choices yield several different closures from one genus-one curve. Set
\[
 d=\frac{14}{25},\qquad k=\frac{\sqrt{429}}{25},\qquad
 P=(0,1),\qquad P'=(0,-1),\qquad Q=(d,k).
\]
Here $d^2+k^2=1$ and $|P-Q|^2=2-2k$ is irrational. The line $L$ is the horizontal axis. We first prove that infinitely many points $(x,0)$ with $x\in\Q$ have rational distances to $P,P',Q$. Consider
\[
 U^2=x^2+1,\qquad V^2=x^2-2dx+1.
\]
The smooth projective model has genus one by \eqref{eq:rh}. With $t=x+1/x$, the formulas
\[
 X=\frac{112}{t},\qquad Y=560\frac{(x-1/x)UV}{xt^2}
\]
give a nonconstant map to the elliptic curve
\[
 Y^2=(X-100)(X-56)(X+56).
\]
Indeed $U^2V^2=x^2t(t-2d)$ and $(x-1/x)^2=t^2-4$. The two rational points $(x,U,V)=(3/4,\pm5/4,17/20)$ map to opposite points with $X=1344/25$. They have infinite order by the Nagell--Lutz theorem. To use the integral short Weierstrass form, replace $X,Y$ by $9X-300,27Y$, respectively. The new abscissa still has denominator $25$.

The map extends to the smooth projective models. Choose one of the two source points as origin and translate its image to the origin on the target. This gives a homomorphism of elliptic curves \cite[Chapter~III]{sil}. The other source point maps to twice a point of infinite order, up to sign. Thus there are infinitely many rational points on the source, giving infinitely many rational $x$.

\paragraph{Two lines.}
Take $A=\{(0,0),P,Q\}$. The solutions on $L$ are dense there by Theorem~\ref{thm:general}. Reflection in the internal bisector at the origin interchanges $P,Q$ and takes $L$ to a distinct line. Theorem~\ref{thm:triangle} gives precisely those two lines as the closure.

\paragraph{One line and isolated points.}
Take $A=\{P,P',Q\}$. As in Section~5, the only possible second line is the perpendicular to $Q$ through the origin, and it contains only finitely many solutions. The two points
\[
 \pm\tfrac34(-k,d)
\]
are off $L$. Their distances to $Q$ are $5/4$, and the distances to $P,P'$ are $17/20,31/20$ in some order. Both points remain solutions after adjoining the origin as a fourth anchor. All the rational $x$ constructed above still work on $L$. This proves sharpness in Theorem~\ref{thm:general}(3).

\paragraph{One line alone.}
Take $A=\{(1,0),P,Q\}$. Put $b=1-d=11/25$ and write a solution as $(1+w,y)$. Taking differences of squared distances gives
\[
 s=y-w\in\Q,\qquad ky-bw\in\Q.
\]
Thus $(k-b)y$ is rational, so $y=R(k+b)$ with $R\in\Q$, since $k^2-b^2$ is nonzero and rational. If $R\ne0$, the rationality of $w^2+y^2=(y-s)^2+y^2$ forces $s=2Rb$ by comparing the coefficient of $k$. Then $w^2+y^2=4R^2b$, which cannot be a rational square. Therefore every solution lies on $L$, and again the solutions are dense there.

\section{Five solutions and a degree bound}
\begin{proof}[Proof of Theorem~\ref{thm:finite}]
We may assume there is an irrational squared distance in $A$. If three solutions are collinear, \eqref{eq:squares} gives the degree bound two directly. Otherwise we have \eqref{eq:pencil} with nonsingular $C$. For each anchor $a_i$ the rational polynomial
\[
 p_i(T)=\det(Q_i+TC)
\]
is cubic with leading coefficient $\det C\ne0$ and root $\lambda$. The anchor coordinates in our affine system belong to $\Q(\lambda)$ by taking kernels. Thus all squared distances in $A$ belong to that field.

Suppose $\lambda$ has degree three. Then all the cubics $p_i$ are identical. We will show that $A$ has at most four elements. Make a common change to orthonormal coordinates $x$ in the original plane, so that $q_i(x)=|x-a_i|^2$ and
\[
 C(x)=x\trans H x+2h\trans x+c
\]
in the affine chart. All determinants acquire the same nonzero factor. To expand $\det(q_i+sC)$, translate $a_i$ to zero, a determinant-one change. The upper left block becomes $I+sH$, the upper right column is $s(Ha_i+h)$ and the bottom right entry is $sC(a_i)$. The first two coefficients after the constant term are
\[
 C(a_i),\qquad C(a_i)\operatorname{tr}(H)-|Ha_i+h|^2 .
\]
Since these are the coefficients of the common cubic at $T=\lambda+s$ up to a fixed factor, both $C(a_i)$ and $|Ha_i+h|^2$ are constant across all anchors.

If $H$ is invertible with distinct eigenvalues, use principal axes at the centre. The constants determine both squared coordinates, since the two equations have coefficient rows $(\alpha,\beta)$ and $(\alpha^2,\beta^2)$ for distinct nonzero eigenvalues $\alpha,\beta$. This gives at most four points. If $H$ has rank one, use orthonormal coordinates in which $C=\alpha x_1^2+\beta x_2+\gamma$ with $\alpha\beta\ne0$ by nonsingularity. The second constant determines $x_1^2$, then the first determines $x_2$. Rank zero is impossible.

In the remaining case $C$ is a circle. Return to the rational affine coordinates $(u,v)$ and translate its centre to zero, a rational change since $C$ has rational coefficients and invertible quadratic part. Rescale $C$ by a nonzero rational to write it as $z\trans G z-1$ with $G$ rational, where $z$ denotes the column of these centred coordinates. The new pencil parameter still has degree three. The Euclidean metric in these coordinates is a scalar multiple of $G$ because $C$ is a circle. Thus the quadratic part of $Q_i$ is also a scalar multiple $\rho G$, with $\rho\in\Q$. At $T=-\rho$ the upper left $2$-by-$2$ block of $Q_i+TC$ vanishes, so its determinant vanishes. This rational root contradicts irreducibility of the cubic.

For sharpness use the classical Dixon configuration of two rectangles \cite{ko}. Choose a transcendental number $t$ sufficiently close to $12$, and positive numbers $a,b,c,d$ satisfying
\[
 a^2=t,\qquad ac=12,\qquad bd=15/4,\qquad
 a^2+b^2+c^2+d^2=65/2.
\]
Indeed $65/2-t-144/t>15/2$ near $12$, so the required $b,d$ exist. Take any three corners of $(\pm a,\pm b)$ as anchors. These include a horizontal pair at squared distance $4t$. All four corners $(\pm c,\pm d)$ are solutions since the squared cross distances are $65/2\pm24\pm15/2$, namely $1,16,49,64$. The upper bound makes these four the entire set.
\end{proof}

\newpage\paragraph{Sharpness of the cubic degree bound.}
In fact four anchors can have a squared distance of degree three and at least eight simultaneous solutions. Let
\[
 F(T)=5-152T+700T^2-544T^3.
\]
Modulo $7$ the polynomial retains degree three and has values $5,2,4,2,1,6,1$ at $0,1,\ldots,6$. Hence it is irreducible over $\Q$. Since $F(1/30)>0$ and $F(1/20)<0$, take a real root $\lambda$ between these numbers. Set
\[
 \mu=(5-8\lambda)/81,\qquad a=1/\sqrt\lambda,\qquad b=1/\sqrt\mu.
\]
For the four anchors $(\pm a,\pm b)$ the horizontal squared distance $4/\lambda$ has degree three. Dividing $F(\lambda)=0$ by $\lambda(5-8\lambda)$ and using the definition of $\mu$ gives
\[
 a^2+b^2+100\lambda+324\mu=65.
\]
Since $96\lambda+972\mu=60$, we also have
\[
 a^2+b^2+196\lambda+1296\mu=125.
\]
Thus the four points $(\pm10/a,\pm18/b)$ have squared distances $65\pm20\pm36$ to the anchors, giving $9,49,81,121$. The four points $(\pm14/a,\pm36/b)$ give $125\pm28\pm72$, namely $25,81,169,225$. These eight distinct points also work for any triangle obtained by deleting one anchor, which still contains a horizontal pair.

\paragraph{Scope.}
The proof gives no test for the finiteness of the locus for four general rational anchors. Even in the irrational case it does not give a uniform count of isolated points. The determinant argument separates out configurations where five solutions would already force strong restrictions on the field of the squared distances.

\paragraph{Provenance.}
OpenAI Codex developed the arguments and examples and drafted the manuscript. Exact arithmetic checks cover the example identities. No human has checked and understood the proofs. No formal verification of these results is claimed.


\begin{thebibliography}{9}
\bibitem{bk}
R.~Barbara and A.~Karam,
\href{https://arxiv.org/abs/1301.4931}{The rational distance problem for isosceles triangles with one rational side},
\emph{Communications in Mathematics and Applications} \textbf{4} (2013), 169--179.
\bibitem{ber}
A.~Bernhard,
\href{https://certxiv.org/abs/certxiv:2612.00060v4}{Rational distances between two planar point sets},
\emph{certXiv} \textbf{1} (2026), 2612.00060v4, manuscript revision 10.
\bibitem{berry}
T.~G.~Berry,
\href{https://matwbn.icm.edu.pl/ksiazki/aa/aa62/aa6246.pdf}{Points at rational distance from the vertices of a triangle},
\emph{Acta Arithmetica} \textbf{62} (1992), 391--398.
\bibitem{ctz}
P.~Corvaja, A.~Turchet and U.~Zannier,
\href{https://doi.org/10.1007/s10711-025-01019-0}{Rational distances from given rational points in the plane},
\emph{Geometriae Dedicata} \textbf{219} (2025), article 59.
\bibitem{falt}
G.~Faltings, Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern,
\emph{Inventiones Mathematicae} \textbf{73} (1983), 349--366.
\bibitem{ko}
M.~D.~Kovalev and S.~Yu.~Orevkov,
\href{https://arxiv.org/abs/2212.11231}{Complete bipartite graphs flexible in the plane},
\emph{Sbornik Mathematics} \textbf{214} (2023), 1390--1414.
\bibitem{sil}
J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves}, second edition,
Graduate Texts in Mathematics 106, Springer, 2009.
\end{thebibliography}
\end{document}